\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Polynomial-time quantified derandomization of sparse threshold circuits of every constant depth},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\bits}{\{0,1\}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\eps}{\varepsilon}
\newcommand{\hq}{\widehat{q}}
\newcommand{\tG}{\widetilde{G}}
\newcommand{\tC}{\widetilde{C}}
\newcommand{\NEXP}{\mathrm{NEXP}}
\newcommand{\TC}{\mathrm{TC}^0}

\title{Polynomial-time quantified derandomization of sparse threshold circuits of every constant depth}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
The quantified derandomization problem with $B(n)$ exceptions asks to decide deterministically whether a circuit on $n$ inputs accepts, or rejects, all but at most $B(n)$ inputs. For threshold circuits of depth $d$ with $n^{1+\eps}$ wires, Tell (STOC 2018) solved it in time $n^{O(\log\log n)^2}$ with $B(n)=\frac1{10}2^{n^{1-\theta\eps}}$ for $\theta=d\cdot 30^{d-1}$. For every depth $d\ge2$ we give an algorithm that runs in time polynomial in $n$ and the circuit's description length and solves it with $B(n)=2^{n^{1-\theta\eps}}$ for every $\theta>3^{d-1}-1$ and every $\eps$ with $0<\eps<1/\theta$, for all sufficiently large $n$. Each layer below the output is removed by a restriction that certifies large-margin gates as nearly constant and fixes the inputs of the others; the fixed values come from conditional expectations and approximate knapsack counting. The ratios $\theta\le1$, at which Chen and Tell (STOC 2019) show that such algorithms for all large depths would give $\mathrm{TC}^0$ lower bounds, are not reached.
\end{abstract}

\noindent{\small\emph{This note is a preprint. Its results may later be combined into a longer paper on derandomization of sparse threshold circuits.}}

\section{Introduction}

This note gives a deterministic polynomial-time algorithm that, for a sparse threshold circuit of constant depth that is promised to give the same answer on all but few inputs, tells which answer that is (Theorem~\ref{thm:main}).

A \emph{threshold gate} outputs $1$ exactly when a weighted sum of its inputs, with integer weights, is at least an integer threshold. A \emph{threshold circuit of depth $d$} has $d$ layers of such gates above its $n$ input variables, the last layer being a single output gate, and its number of \emph{wires} is the sum of the fan-ins of its gates; Section~\ref{sec:prelim} has the exact model. Constant-depth threshold circuits of polynomial size form the class $\TC$, and a deterministic algorithm that estimates the acceptance probability of such circuits in non-trivial time would separate $\TC$ from $\NEXP$ (see~\cite[Section~1]{Tel18} and the references there). The best known lower bounds for this model are of the following form: Impagliazzo, Paturi and Saks~\cite{IPS97} proved that a threshold circuit of depth $d$ computing the parity of $n$ variables has at least $n^{1+c\,b^{-d}}$ wires, for constants $c>0$ and $b\le3$ independent of $n$ and $d$, and Chen, Santhanam and Srinivasan~\cite{CSS16} proved correlation bounds for parity against threshold circuits of depth $d$ with $n^{1+\eps_d}$ wires, for some $\eps_d>0$.

Goldreich and Wigderson~\cite{GW14} introduced a relaxed problem, described in~\cite[Section~1.1]{Tel18}. For a function $B=B(n)$, the \emph{quantified derandomization problem with $B$ exceptions} is: given a circuit $C$ on $n$ inputs, decide deterministically between the case that $C$ accepts all but at most $B(n)$ of its $2^n$ inputs and the case that $C$ rejects all but at most $B(n)$ of them. Tell~\cite[Theorems~1.1 and~5.1]{Tel18} (first posted in 2017) gave an algorithm for linear threshold circuits of depth $d$ with at most $n^{1+\eps}$ wires and $B(n)=\frac{1}{10}2^{n^{1-\delta}}$, $\delta=d\cdot 30^{d-1}\cdot\eps$, running in time $n^{O(\log\log n)^2}$; with $\eps=1024^{-d}$ this covers $B(n)=2^{n^{1-1/5d}}$. He also proved~\cite[Theorem~1.2, Corollary~1.3]{Tel18} that an algorithm for $n^{1+O(1/d)}$ wires and $B(n)=2^{n^{1-1/5d}}$ running in time $2^{n^{1/4^{d}}}$ would imply $\NEXP\not\subseteq\TC$. Chen and Tell~\cite[Theorem~4, Corollary~5]{CT19} (first posted in 2018) gave a reduction from sparser circuits: the same conclusion holds if for a fixed $c$ with $1<c<c_\ast=(1+\sqrt5)/2$ and every sufficiently large $d$ there is an algorithm for depth $d$ and $n^{1+c^{-d}}$ wires running in time $2^{n^{o(1)}}$, where the number of exceptions is $2^{n^{1-c^{-d}}}$ in the statement of their Theorem~4 and $2^{n^{1-c_\ast^{-d}}}$ in its restatement~\cite[Theorem~44]{CT19}, whose wire bound is smaller for every sufficiently large $d$. Kabanets and Lu~\cite[Theorem~3]{KL18} (2018) treated circuits of polynomial threshold gates of low degree with $n^{1+1/c^{d}}$ wires, $c\ge 122$, and $B(n)=2^{n^{1-7/\sqrt c}}$, in quasi-polynomial time.

Write the number of exceptions as $2^{n^{1-\theta\eps}}$ when the circuit has $n^{1+\eps}$ wires, so that $\theta$ is the ratio of the exponent lost in the exceptions to the exponent gained in the wires. Tell's theorem has $\theta=d\cdot30^{d-1}$. This note gives a polynomial-time algorithm for every $\theta>3^{d-1}-1$. Logarithms are to base~$2$. The \emph{description length} of a circuit is the total number of bits of its weights and thresholds, written in binary.

\begin{theorem}\label{thm:main}
Let $d\ge 2$ be an integer, let $\theta>3^{d-1}-1$ be real and let $\eps$ be real with $0<\eps<1/\theta$. There are a deterministic algorithm $\mathcal{A}$, constants $c_1,c_2>0$ and an integer $n_0=n_0(d,\theta,\eps)$ such that for every $n\ge n_0$ and every threshold circuit $C$ of depth $d$ on $n$ inputs with at most $n^{1+\eps}$ wires and description length $L$:
\begin{enumerate}[(a)]
\item $\mathcal{A}$ on input $C$ halts within $n^{c_1}L^{c_2}$ steps;
\item if $C$ accepts all but at most $2^{n^{1-\theta\eps}}$ of its $2^n$ inputs, then $\mathcal{A}$ accepts $C$;
\item if $C$ rejects all but at most $2^{n^{1-\theta\eps}}$ of its $2^n$ inputs, then $\mathcal{A}$ rejects $C$.
\end{enumerate}
\end{theorem}

The admissible ratios are $\theta>2$ at depth two, $\theta>8$ at depth three, $\theta>26$ at depth four and $\theta>80$ at depth five. Taking $\theta=3^{d-1}$ and $\eps=c^{-d}$ gives the statement in the parameters of~\cite{CT19}:

\begin{corollary}\label{cor:ct}
For every integer $d\ge2$ and every real $c>0$ with $c^d>3^{d-1}$ (for example every $c\ge3$), the quantified derandomization problem for threshold circuits of depth $d$ with at most $n^{1+c^{-d}}$ wires and $B(n)=2^{n^{1-\delta}}$ exceptions, $\delta=\frac13(3/c)^{d}$, is solved for all sufficiently large $n$ by a deterministic algorithm running in time polynomial in $n$ and the description length.
\end{corollary}

\paragraph{Scope.} Theorem~\ref{thm:main} is a statement for every $n\ge n_0(d,\theta,\eps)$, and no value of $n_0$ is computed; the $n_0$ of the proof is large, because condition~\eqref{eq:q3} of Section~\ref{sec:params} needs the power $n^{g_j/2-u_{j-1}}$ (with $g_j$, $u_j$ and $\sigma$ defined there), whose exponent is less than $\sigma/2$, to exceed a constant times $\log^2n$. The circuit is given explicitly, with integer weights in binary, and the running time is polynomial in $n$ and the description length; the algorithm is not a pseudorandom generator. The number of exceptions $2^{n^{1-\theta\eps}}$ is an upper bound in the promise, for fixed $\theta>3^{d-1}-1$ and $0<\eps<1/\theta$; in particular the wire exponent satisfies $\eps<1/(3^{d-1}-1)$. The theorem says nothing for $\theta\le3^{d-1}-1$ (at depth two, for $\theta\le2$). It does not give the hypotheses of~\cite[Theorems~4 and~44]{CT19}: Theorem~4 there has $\theta=1$, at $\eps=c^{-d}$ with $1<c<c_\ast$ and every sufficiently large $d$, and Theorem~44 has $\theta<1$. No circuit lower bound is derived in this note.

\paragraph{Comparison with earlier bounds.} The proof of~\cite[Proposition~5.11]{Tel18} keeps at least $n^{1-24\sum_{i\le d-2}30^{i}\eps}$ live variables (its Eq.~(5.3)), which is the ratio $24(30^{d-1}-1)/29$: $24$ at depth two and $744$ at depth three, where the stated $d\cdot30^{d-1}$ is $60$ and $2700$. Chen and Tell remark~\cite[footnote~9]{CT19}, without a proof, that the construction can be optimized so that $30$ is replaced by some constant $\alpha>3$; in their form the known algorithm handles $n^{1+c^{-d}}$ wires for $c>30$ with $\delta=(d/30)(30/c)^{d}$. With $30$ replaced by $\alpha\ge3$ this is $\delta=(d/\alpha)(\alpha/c)^{d}$, which is larger than the $\delta=\frac13(3/c)^d$ of Corollary~\ref{cor:ct} for every $d\ge2$; so the corollary gives an algorithm of the kind the remark describes, with smaller $\delta$ and in polynomial time. Tell's open problem~\cite[Section~8]{Tel18} asks for a deterministic algorithm that, for circuits with $n^{1+O(1/d)}$ wires, finds in time at most $2^{n^{1/4^d}}$ a set of at least $10\cdot2^{n^{1-1/5d}}$ inputs on which the circuit is $1/10$-close to a function from a class whose acceptance probability can be estimated in sub-exponential time. For $n^{1+a_0/d}$ wires, $a_0>0$ a constant, this is the ratio $\theta=1/(5a_0)$, the same for every $d$, while Theorem~\ref{thm:main} needs $\theta>3^{d-1}-1$.

At depth two,~\cite[Theorem~7.2]{Tel18} gives a pseudorandom generator with seed length $O(\log n\,(\log\log n)^2)$ for circuits with $n^{3/2-\eta}$ wires and $B(n)=2^{n^{\eta/2}}$; with $\eps=1/2-\eta$ this is the ratio $\theta=3/(4\eps)+1/2$, and by our computation its proof, which keeps $n^{\delta'}/2$ live variables for any $\delta'$ chosen strictly between $\eta/2$ and $2\eta/3$, supports every $\theta>(2+2\eps)/(3\eps)$. Such a $\theta$ lies below a given $\theta_0>2$ exactly when $\eps>2/(3\theta_0-2)$, so for these large $\eps$ the exception bound of Theorem~\ref{thm:main} at depth two can also be reached through Tell's proof, in time $n^{O(\log\log n)^2}$.

Pseudorandom generators give other regimes: seed length $O(n^{1-\delta})$ with error $2^{-n^{\delta}}$ for depth-$d$ circuits with $n^{1+\delta}$ wires, $\delta\le100^{-d}$~\cite[Theorem~1.1]{HHTT21}; functions of few halfspaces of small decision-tree size~\cite{GOWZ10}; and $k$-out-of-$m$ thresholds of halfspaces~\cite{QYZZ26} (September 2026).

\paragraph{Idea of the proof.} The circuit is restricted to a subcube in $d-1$ stages, one per layer below the output. In a stage a set of live variables is sampled with density $p$ from a $5$-wise independent family (Lemma~\ref{lem:kwise}) and all other variables are fixed. A gate of the current layer whose fixed part leaves its threshold at distance at least $2\sqrt{\lambda q}$ from the mean of its live part, where $q$ is the sum of its squared live weights and $\lambda=O(\log n)$, is \emph{certified}: by Hoeffding's inequality it is constant on all but a $1/\mathrm{poly}(n)$ fraction of the subcube. A gate with at most one live input is a literal. Every other gate has all its live inputs fixed as well. A Littlewood--Offord bound at the scale $\sqrt{\lambda q}$ shows that a gate of fan-in $f$ loses $O(\log^2 n\cdot p^{3/2}f)$ live variables in expectation, so a circuit with $W$ wires loses $O(\log^2n\cdot p^{3/2}W)$ of the about $pk$ surviving ones, where $k$ is the current number of live variables. This is affordable when $p$ is a little below $(k/W)^2$: the live count drops from $k$ to about $k^3/W^2$ while the wire count does not drop. Writing $k=n^{1+\eps-u}$, the exponent $u$ triples in each stage, from $\eps$ to $3^{d-1}\eps$, which is where $3^{d-1}-1$ comes from. The fixed values are found by conditional expectations; the probabilities needed are probabilities that an integer linear form of uniform bits lies in an interval, which deterministic approximate counting of knapsack solutions (Theorem~\ref{thm:knapsack}) supplies. A second term in the potential keeps every gate certified in an earlier stage certified. On the final subcube the circuit agrees, on all but $1/16$ of the points, with one threshold function of the live variables, and whether such a function accepts at least half of its inputs is read off its threshold.

At depth two, for $\eps\le1/2$ and $\theta\eps<1/2$, the averaging analysis of the argument cannot go below $\theta=2$, and this is a property of the averaging over the fixed values rather than of the bookkeeping:

\begin{proposition}\label{prop:avg}
Let $\theta$ and $\eps$ be real with $0<\theta<2$, $0<\eps\le 1/2$ and $\theta\eps<1/2$. There is $s_0$ such that for every prime $s\ge s_0$, with $n=s^2$ and $M=\lfloor n^{\eps}/2\rfloor$, the depth-two circuit $C_{s,M}$ of Appendix~\ref{sec:avg}, which has at most $n^{1+\eps}$ wires, has the following property. For every set $S\subseteq[n]$ of live variables, every integer $J$ with $0\le J<\lfloor n^{1/2-\theta\eps}/4\rfloor$ and every choice of radii $r_\Lambda\ge 2\ell_\Lambda^{1/2}$, where $\ell_\Lambda$ is the number of live inputs of the bottom gate $\Lambda$: if every bottom gate with more than $J$ live inputs whose margin after fixing the variables outside $S$ to $\alpha$ is below $r_\Lambda$ in absolute value has its live inputs removed from $S$, then the expected number of live variables that remain, over a uniform $\alpha$, is less than $n^{1-\theta\eps}/2+1/2$.
\end{proposition}

The stage of our algorithm is the case $J=1$, $r_\Lambda=2(\lambda\ell_\Lambda)^{1/2}$, and its analysis bounds the number of removed variables by its expectation; so that analysis cannot leave $n^{1-\theta\eps}$ live variables on $C_{s,M}$ when $\theta<2$. The proposition does not exclude other ways of choosing the fixed values (Appendix~\ref{sec:avg} gives one for $C_{s,M}$). Zhou and Li~\cite[Theorem~1.11]{ZL26} proved earlier a limit of this kind for another family and another count (Appendix~\ref{sec:avg}).

\paragraph{Proof map.} Lemma~\ref{lem:interval} (interval probabilities, from knapsack counting) and Lemma~\ref{lem:greedy} (conditional expectations) give the fixed values in Lemma~\ref{lem:stage}. Lemma~\ref{lem:kwise} supplies the live sets. Lemmas~\ref{lem:erdos} and~\ref{lem:scale} (anticoncentration) and Lemma~\ref{lem:empty} give Lemma~\ref{lem:gate}, the expected loss of one gate, which Lemma~\ref{lem:stage} sums over a layer. Lemma~\ref{lem:error} (the restricted circuit is close to a threshold function) and Lemma~\ref{lem:maj} (majority value of a threshold function) give the decision in the proof of Theorem~\ref{thm:main}. Lemma~\ref{lem:gate} is proved in Appendix~\ref{app:gate} and Proposition~\ref{prop:avg} in Appendix~\ref{sec:avg}.

\paragraph{Credit and priority.} The plan of the restriction (replace gates that are close to a constant by that constant, fix every input of the other gates, keep the earlier replacements valid under later restrictions, repeat $d-1$ times) is Tell's~\cite[Propositions~5.9 and~5.11]{Tel18}, who derandomized the random restriction behind the correlation bounds of~\cite{CSS16}, and Kabanets and Lu's for polynomial threshold gates~\cite[Lemmas~16 and~17]{KL18}. That a restriction with live density $p$ leaves a threshold gate on $f$ variables depending on more than one variable with probability $O(fp^{3/2})$ is due to Kane and Williams~\cite[Lemma~3.1]{KW16}, with a derandomized form in~\cite[Proposition~7.1]{Tel18}. Lemma~\ref{lem:erdos} is Erd\H{o}s's~\cite{Erd45}. The counting algorithm is from~\cite{GKMSVV11,SVV12}. To our knowledge, for no depth $d\ge2$ and no ratio $\theta$ has a deterministic polynomial-time algorithm for the problem of Theorem~\ref{thm:main} been stated before.

\section{Preliminaries}\label{sec:prelim}

For a statement $P$, $[P]$ is $1$ if $P$ holds and $0$ otherwise; $[n]=\{1,\dots,n\}$; ``uniform'' means uniformly distributed.

\paragraph{Circuits.} A \emph{threshold circuit of depth $d$} on inputs $x_1,\dots,x_n$ consists of gates arranged in layers $1,\dots,d$, where layer $d$ is one gate, the \emph{output gate}. A gate $G$ of layer $j$ has wires from input variables and from gates of layers below $j$, at most one wire from each, every wire with a nonzero integer weight, and an integer threshold; $G$ outputs $1$ if the sum of the weights of its wires that carry the value $1$ is at least its threshold, and $0$ otherwise. $C(x)$ is the output of the output gate. The number of wires of $C$ is the total number of wires into its gates, and the description length $L$ is the number of bits of all weights and thresholds in binary, so $L$ is at least the number of wires.

\paragraph{Restrictions.} A \emph{restriction} $\rho=(R,z)$ is a set $R\subseteq[n]$ of \emph{live} coordinates and a point $z\in\bits^{[n]\setminus R}$. For $y\in\bits^{R}$, $\rho(y)\in\bits^n$ is the point that equals $y$ on $R$ and $z$ outside $R$. The points $\rho(y)$ form a subcube with $2^{|R|}$ points.

\begin{theorem}[{Hoeffding~\cite[Theorem~2]{Hoe63}}]\label{thm:hoeffding}
Let $X_1,\dots,X_k$ be independent random variables with $X_i\in[a_i,b_i]$, and let $X=\sum_iX_i$. For every $s>0$, $\Pr[X-\E X\ge s]\le\exp\bigl(-2s^2/\sum_i(b_i-a_i)^2\bigr)$, and the same bound holds for $\Pr[X-\E X\le -s]$.
\end{theorem}

\begin{theorem}[{Gopalan, Klivans, Meka, \v{S}tefankovi\v{c}, Vempala and Vigoda~\cite[Theorem~1.1]{GKMSVV11}; see also~\cite{SVV12}}]\label{thm:knapsack}
There is a deterministic algorithm that, given nonnegative integers $w_1,\dots,w_k$, an integer $c_0\ge0$ and $\gamma\in(0,1)$, outputs a number $Z'$ with $Z\le Z'\le(1+\gamma)Z$, where $Z$ is the number of $u\in\bits^k$ with $\sum_iw_iu_i\le c_0$. Its running time is polynomial in the bit length of the input and in $1/\gamma$.
\end{theorem}

\begin{lemma}[interval probabilities]\label{lem:interval}
There is a deterministic algorithm that, given integers $v_1,\dots,v_k$ and integers $a\le b$ in binary and an integer $t\ge2$, outputs a number within $2/t$ of $\Pr_u\bigl[a\le\sum_iv_iu_i\le b\bigr]$, where $u\in\bits^k$ is uniform, in time polynomial in $k$, $t$ and the bit length of the input.
\end{lemma}

\begin{proof}
The probability is $\Pr[\sum_iv_iu_i\le b]-\Pr[\sum_iv_iu_i\le a-1]$, so it suffices to compute $\Pr[\sum_iv_iu_i\le b_0]$ within $1/t$ for an integer $b_0$. Replace $u_i$ by $1-u_i$ for every $i$ with $v_i<0$; this is a bijection of the cube, and the event becomes $\sum_i|v_i|u_i\le c_0$ with $c_0=b_0+\sum_{i:v_i<0}|v_i|$. If $c_0<0$ the probability is $0$. Otherwise run the algorithm of Theorem~\ref{thm:knapsack} with $\gamma=1/t$ and divide its output by $2^k$: since $Z\le2^k$, the result lies between the probability $Z/2^k$ and $Z/2^k+1/t$. (Both estimates in the difference err upward by at most $1/t$, so the error is in fact at most $1/t$; the bound $2/t$ is all that is used below.)
\end{proof}

\begin{lemma}[$5$-wise independent live sets]\label{lem:kwise}
Let $n\ge2$, let $a$ be an integer with $1\le a\le\lceil\log n\rceil$ and let $p=2^{-a}$. In time polynomial in $n$ one can list a multiset $\Xi$ of at most $(4n)^5$ vectors $\xi\in\bits^n$ such that, for $\xi$ uniform in $\Xi$, every coordinate is $1$ with probability $p$ and every set of at most five coordinates is independent. Hence the expectation of every polynomial in $\xi_1,\dots,\xi_n$ in which each monomial involves at most five distinct variables equals its expectation when the $\xi_i$ are independent bits with $\Pr[\xi_i=1]=p$.
\end{lemma}

\begin{proof}
Let $b=\lceil\log n\rceil+1$ and let $\mathbb{F}$ be the field with $2^b$ elements, so $n\le|\mathbb{F}|\le4n$; an irreducible polynomial of degree $b$ over the field with two elements is found by trying every polynomial of degree $b$, in time polynomial in $n$, and the elements of $\mathbb{F}$ are written as $b$-bit strings. Fix distinct $\chi_1,\dots,\chi_n\in\mathbb{F}$. For each $\phi=(\phi_0,\dots,\phi_4)\in\mathbb{F}^5$ let $P_\phi(X)=\phi_0+\phi_1X+\phi_2X^2+\phi_3X^3+\phi_4X^4$ and let $\xi_i=1$ exactly when the first $a$ bits of $P_\phi(\chi_i)$ are $0$. For any set of at most five indices, the map from $\phi$ to the values of $P_\phi$ at the corresponding points is linear and onto (a polynomial of degree at most four takes prescribed values at up to five distinct points), so for uniform $\phi$ these values are independent and uniform in $\mathbb{F}$, and each $\xi_i$ is $1$ with probability $2^{b-a}/2^b=p$. The last sentence holds by linearity of expectation, after reducing powers with $\xi_i^2=\xi_i$.
\end{proof}

\begin{lemma}[conditional expectations with approximate estimates]\label{lem:greedy}
Let $F:\bits^\ell\to\mathbb{R}$, and for $\pi\in\bits^{k}$, $k\le\ell$, let $E(\pi)=\E_u[F(\pi,u)]$ with $u\in\bits^{\ell-k}$ uniform. Let $\mu\ge0$, and suppose that for every $k<\ell$, every $\pi\in\bits^k$ and every bit $\beta$ a number $\widetilde E(\pi\beta)$ with $|\widetilde E(\pi\beta)-E(\pi\beta)|\le\mu$ is given. Let $\pi_0$ be empty and $\pi_{k+1}=\pi_k\beta$, where $\beta$ minimizes $\widetilde E(\pi_k\beta)$, with $\beta=0$ in case of a tie. Then $F(\pi_\ell)\le E(\pi_0)+2\ell\mu$.
\end{lemma}

\begin{proof}
$E(\pi)=\frac12(E(\pi0)+E(\pi1))\ge\min_\beta E(\pi\beta)$. For the chosen $\beta^*$, $E(\pi\beta^*)\le\widetilde E(\pi\beta^*)+\mu=\min_\beta\widetilde E(\pi\beta)+\mu\le\min_\beta E(\pi\beta)+2\mu\le E(\pi)+2\mu$. Apply this $\ell$ times and note $E(\pi_\ell)=F(\pi_\ell)$.
\end{proof}

\begin{lemma}[majority value of a threshold function]\label{lem:maj}
Let $c_1,\dots,c_k$ and $T$ be reals, let $y\in\bits^k$ be uniform and $Y=\sum_ic_iy_i$. If $\Pr[Y\ge T]>1/2$ then $2T\le\sum_ic_i$, and if $\Pr[Y\ge T]<1/2$ then $2T>\sum_ic_i$.
\end{lemma}

\begin{proof}
Let $Y_0=\frac12\sum_ic_i$. The map $y\mapsto1-y$ shows that $Y$ and $2Y_0-Y$ have the same distribution, so $\Pr[Y>Y_0]=\Pr[Y<Y_0]\le1/2$. If $T>Y_0$ then $\Pr[Y\ge T]\le\Pr[Y>Y_0]\le1/2$. If $T\le Y_0$ then $\Pr[Y\ge T]\ge\Pr[Y\ge Y_0]=1-\Pr[Y<Y_0]\ge1/2$. The two claims are the contrapositives.
\end{proof}

\section{Anticoncentration and the loss of one gate}\label{sec:anti}

\begin{lemma}[{Erd\H{o}s~\cite{Erd45}}]\label{lem:erdos}
Let $v\in\mathbb{R}^k$, let $\alpha\in\bits^k$ be uniform and $Z=\sum_iv_i\alpha_i$. Let $s>0$ and suppose that $N=\#\{i:|v_i|\ge s\}\ge1$. Then $\Pr[Z\in[\zeta,\zeta+s)]\le N^{-1/2}$ for every real $\zeta$.
\end{lemma}

\begin{proof}
Let $\Gamma=\{i:|v_i|\ge s\}$ and condition on the coordinates outside $\Gamma$. For $i\in\Gamma$ put $\beta_i=\alpha_i$ if $v_i>0$ and $\beta_i=1-\alpha_i$ if $v_i<0$; then $\beta$ is uniform in $\bits^\Gamma$ and $Z$ is a constant plus $\sum_{i\in\Gamma}|v_i|\beta_i$. If $\beta\le\beta'$ coordinatewise and $\beta\ne\beta'$, the two values of $Z$ differ by at least $s$, so the $\beta$ with $Z\in[\zeta,\zeta+s)$ form an antichain, which has at most $\binom{N}{\lfloor N/2\rfloor}$ members by Sperner's theorem~\cite{Spe28}. Finally $\binom{N}{\lfloor N/2\rfloor}\le2^NN^{-1/2}$: for $N=2\iota$, $\bigl(\binom{2\iota}{\iota}4^{-\iota}\bigr)^2=\prod_{j\le\iota}\bigl(\frac{2j-1}{2j}\bigr)^2\le\prod_{j\le\iota}\frac{2j-1}{2j+1}=\frac1{2\iota+1}$, and for $N=2\iota+1$, $\binom{2\iota+1}{\iota}2^{-2\iota-1}=\binom{2\iota}{\iota}4^{-\iota}\cdot\frac{2\iota+1}{2\iota+2}\le\frac{(2\iota+1)^{1/2}}{2\iota+2}\le(2\iota+1)^{-1/2}$.
\end{proof}

For an integer $k\ge1$ let $\kappa_k=\bigl(32(\log_4(2k)+2)\bigr)^{1/2}$; it is nondecreasing in $k$ and at least $1$.

\begin{lemma}[anticoncentration at scale $r$]\label{lem:scale}
Let $v$, $\alpha$ and $Z$ be as in Lemma~\ref{lem:erdos} (its numbers $s$ and $N$ are not used here), let $r>0$ and $V=\sum_i\min(v_i^2,r^2)$. If $V>0$, then $\Pr[|Z-\zeta|<r]\le\kappa_k\,rV^{-1/2}$ for every real $\zeta$.
\end{lemma}

\begin{proof}
Let $P=\Pr[|Z-\zeta|<r]$. If $P=0$ or $V<r^2$ the bound holds because $\kappa_k\ge1\ge P$, so let $P>0$ and $V\ge r^2$. For $h\ge0$ let $r_h=r2^{-h}$ and $N_h=\#\{i:|v_i|\ge r_h\}$. The interval $(\zeta-r,\zeta+r)$ is covered by $2^{h+1}$ half-open intervals of length $r_h$, so Lemma~\ref{lem:erdos} gives $P\le2^{h+1}N_h^{-1/2}$ when $N_h\ge1$; in every case $N_h\le4^{h+1}/P^2$. An index with $|v_i|\ge r_0$ contributes $r^2=r_0^2$ to $V$ and is counted in $N_0$; an index with $r_h\le|v_i|<r_{h-1}$, $h\ge1$, contributes less than $r_{h-1}^2=4r_h^2$ and is counted in $N_h$; every other index contributes less than $r_{h_0}^2$, for each $h_0\ge0$. Hence for every $h_0\ge0$,
\[V\le\sum_{h=0}^{h_0}4r_h^2N_h+kr_{h_0}^2\le\frac{16(h_0+1)r^2}{P^2}+kr^24^{-h_0}.\]
Take $h_0=\lceil\log_4(2kr^2/V)\rceil$. Since $r^2\le V\le kr^2$, we have $1\le h_0\le\log_4(2k)+1$ and $kr^24^{-h_0}\le V/2$. So $V/2\le16(h_0+1)r^2/P^2$, that is, $P\le(32(h_0+1))^{1/2}rV^{-1/2}\le\kappa_krV^{-1/2}$.
\end{proof}

\begin{lemma}[no live variable in a set]\label{lem:empty}
Let $0<p\le1$ and let $\xi_1,\dots,\xi_f$ be random bits with $\Pr[\xi_i=1]=p$, every set of at most five of which is independent. Let $H\subseteq[f]$ with $|H|=N\ge1$ and $\Omega\subseteq[f]\setminus H$ with $|\Omega|\le3$. Then
\[\E\Bigl[\prod_{i\in\Omega}\xi_i\cdot\bigl[\xi_i=0\text{ for every }i\in H\bigr]\Bigr]\le p^{|\Omega|}\nu_N,\qquad \nu_N=\min\bigl(1,1/(pN)\bigr).\]
\end{lemma}

\begin{proof}
Bounding the indicator by $1$ gives $p^{|\Omega|}$. If $\xi_i=0$ for every $i\in H$ then $\sum_{i\in H}(p-\xi_i)=pN$, so the indicator is at most $\bigl(\sum_{i\in H}(p-\xi_i)\bigr)^2/(pN)^2$. After multiplication by $\prod_{i\in\Omega}\xi_i$ every monomial involves at most five distinct variables, so the expectation equals its value for independent bits, $p^{|\Omega|}\cdot Np(1-p)\le p^{|\Omega|}pN$. Dividing by $(pN)^2$ gives $p^{|\Omega|}/(pN)$.
\end{proof}

The next lemma is the estimate behind the exponent $3/2$. Let $f\ge2$, let $w_1,\dots,w_f$ be reals with $|w_1|\ge|w_2|\ge\dots\ge|w_f|>0$, and let $\lambda\ge1$. For $A\subseteq[f]$ with $|A|\ge2$ put
\[q(A)=\sum_{i\in A}w_i^2,\qquad r(A)=2(\lambda q(A))^{1/2},\qquad V(A)=\sum_{i\in[f]\setminus A}\min\bigl(w_i^2,r(A)^2\bigr),\]
$\Psi(A)=\min\{1,\kappa_f\,r(A)V(A)^{-1/2}\}$, read as $1$ when $V(A)=0$, and $\Phi(A)=|A|\Psi(A)$; put $\Phi(A)=0$ when $|A|\le1$. By Lemma~\ref{lem:scale}, $\Psi(A)$ bounds the probability that $\bigl|\sum_{i\notin A}w_i\alpha_i-\zeta\bigr|<r(A)$ for uniform bits $\alpha_i$, for every real $\zeta$. When $A$ is the set of live inputs of a gate, $\Phi(A)$ is therefore the number $|A|$ of live variables that the gate loses if it fails, times a bound on the probability that it fails.

\begin{lemma}[loss of one gate]\label{lem:gate}
Let $f$, $w$, $\lambda$ and $\Phi$ be as above, let $0<p\le1$, let $\xi_1,\dots,\xi_f$ be random bits with $\Pr[\xi_i=1]=p$, every set of at most five of which is independent, and let $A=\{i:\xi_i=1\}$. Then
\[\E[\Phi(A)]\le31\,\kappa_f\lambda^{1/2}(2+\log f)\,p^{3/2}f.\]
\end{lemma}

The proof is in Appendix~\ref{app:gate}. Its mechanism: let $j$ be the heaviest live index. The $j-1$ heavier weights are all fixed and each contributes at least $w_j^2$ to $V(A)$, so the gate fails the margin test with probability about $(\lambda/j)^{1/2}$ once the lighter live weights are accounted for; and the heaviest live index is $j$ with probability at most $p\min(1,1/(pj))$. Summing over $j$ gives $p^{1/2}$ per live pair, and the expected number of live pairs with a fixed heaviest element is about $p^2f$ per index.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Fix $d$, $\theta$, $\eps$ as in the theorem and put $m=d-1$. Since $\theta>3^{m}-1\ge2$ we have $\eps<1/2$. Let $C$ be a threshold circuit of depth $d$ on $n\ge2$ inputs with at most $n^{1+\eps}\le n^2$ wires. Gates with no path to the output gate are deleted; this changes neither $C$ nor the bound on the wires. Let $\cG$ be the set of gates other than the output gate. Each of them has a wire to another gate, so $|\cG|\le n^2$.

\subsection{States and collapsed forms}

Let $0\le j\le m$. A \emph{state after stage $j$} consists of a restriction $\rho=(R,z)$ and, for every gate $G$ of layers $1,\dots,j$, one of two kinds of \emph{status}:
\begin{itemize}[label=$\bullet$]
\item \emph{literal}: a function $h_G:\bits^R\to\bits$ that is constant or equal to $y_i$ or to $1-y_i$ for one $i\in R$;
\item \emph{certified}: a bit $b_G$, a positive integer $\hq_G$ and the stage $j_G\in\{1,\dots,j\}$ at which $G$ was certified.
\end{itemize}
The \emph{status value} of $G$ is the function $h_G$, respectively the constant $b_G$. For a gate $G$ of a layer at most $j+1$, substitute in its weighted sum $z_i$ for every fixed input, $y_i$ for every live input and the status value for every gate that $G$ reads. Each status value is $0$, $1$, $y_i$ or $1-y_i$ for one $i\in R$, so the result, after collecting terms, is the \emph{collapsed form} (for example, a wire of weight $w$ from a gate with status value $1-y_i$ adds $-w$ to the coefficient of $y_i$ and lowers the threshold by $w$)
\[\tG(y)=\Bigl[\sum_{i\in R}c_{G,i}y_i\ge t_G\Bigr]\]
with integers $c_{G,i}$ and $t_G$ that are computed from the state. Put
\[I_G=\{i\in R:c_{G,i}\ne0\},\qquad q_G=\sum_{i\in I_G}c_{G,i}^2,\qquad D_G=t_G-\tfrac12\sum_{i\in I_G}c_{G,i};\]
$D_G$ is the \emph{margin} of $G$, and $\tG(y)=1$ exactly when $\sum_{i\in I_G}c_{G,i}(y_i-\frac12)\ge D_G$. For example, if $G=[x_1+2x_2-x_3+g\ge2]$, where $g$ is a literal gate with $h_g=1-y_2$, $R=\{1,2\}$ and $z_3=1$, the weighted sum becomes $y_1+2y_2-1+(1-y_2)=y_1+y_2$, so $c_{G,1}=c_{G,2}=1$, $t_G=2$, $q_G=2$ and $D_G=1$. Two facts are used throughout.

\emph{Fan-in.} Each nonzero $c_{G,i}$ comes from the wire of $G$ from the input $x_i$ or from a wire of $G$ from a literal gate whose function depends on $y_i$, so $|I_G|$ is at most the number of wires into $G$.

\emph{Further fixing.} Suppose that the variables of a set $R\setminus R'$ are fixed to values $x_i$ and every literal function is restricted accordingly. Then the collapsed form of every gate in the new state is the old one with $y_i=x_i$ substituted for $i\in R\setminus R'$: the coefficients $c_{G,i}$, $i\in R'$, are unchanged, $q_G$ does not increase, the function $\tG$ is restricted, and
\begin{equation}\label{eq:drift}
D_G^{\mathrm{new}}=D_G-\sum_{i\in I_G\setminus R'}c_{G,i}\bigl(x_i-\tfrac12\bigr).
\end{equation}

The parameters $\lambda$ and $e_0,\dots,e_m$ are fixed in Section~\ref{sec:params}. A state after stage $j$ is \emph{valid} if
\begin{enumerate}[(V1)]
\item every literal gate $G$ has $h_G=\tG$;
\item every certified gate $G$ has $q_G\le\hq_G$, $|D_G|\ge(\lambda\hq_G)^{1/2}\bigl(1-\frac{j-j_G}{2m}\bigr)$ and $b_G=[D_G<0]$;
\item $|R|\ge n^{e_j}/8^{j}$.
\end{enumerate}

\begin{lemma}[error of a valid state]\label{lem:error}
In a valid state after stage $m$, let $\tC$ be the collapsed form of the output gate. Then $\Pr_y[C(\rho(y))\ne\tC(y)]\le|\cG|e^{-\lambda/2}$ for uniform $y\in\bits^R$.
\end{lemma}

\begin{proof}
Let $G$ be certified. By (V2) and $j_G\ge1$, $|D_G|\ge(\lambda\hq_G)^{1/2}\frac{m+1}{2m}>\frac12(\lambda\hq_G)^{1/2}>0$. If $q_G=0$ then $\tG$ is the constant $[0\ge D_G]=[D_G<0]=b_G$. If $q_G>0$, the variables $c_{G,i}(y_i-\frac12)$, $i\in I_G$, are independent with mean $0$ and ranges of length $|c_{G,i}|$, so by Theorem~\ref{thm:hoeffding} and $q_G\le\hq_G$,
\[\Pr_y[\tG(y)\ne b_G]\le\exp\bigl(-2D_G^2/q_G\bigr)\le\exp\bigl(-\lambda\hq_G/(2q_G)\bigr)\le e^{-\lambda/2}.\]
By the union bound, with probability at least $1-|\cG|e^{-\lambda/2}$ every certified gate has $\tG(y)=b_G$. For such a $y$, induction on the layer shows that the value of every gate of layers $1,\dots,m$ at $\rho(y)$ equals its status value at $y$: if this holds for the gates that $G$ reads, then the value of $G$ at $\rho(y)$ is $\tG(y)$, which is $h_G(y)$ by (V1) for a literal gate and $b_G$ for a certified one. Then the output gate has the value $\tC(y)$ at $\rho(y)$.
\end{proof}

\subsection{Parameters}\label{sec:params}

Choose $\sigma>0$ with $\sigma(3^m-1)/2<(\theta-3^m+1)\eps$, which is possible because $\theta>3^m-1$. Put $e_0=1$ and, for $j=1,\dots,m$ in turn, choose a rational $g_j$ in the following open interval of positive length:
\begin{equation}\label{eq:g}
2(1+\eps-e_{j-1})<g_j<2(1+\eps-e_{j-1})+\sigma
\end{equation}
and put $e_j=e_{j-1}-g_j$. With $u_j=1+\eps-e_j$ this reads $u_0=\eps$ and $3u_{j-1}<u_j<3u_{j-1}+\sigma$, so $u_j<3^j\eps+\sigma(3^j-1)/2$ by induction, and therefore
\[e_m>1+\eps-3^m\eps-(\theta-3^m+1)\eps=1-\theta\eps>0.\]
Moreover $g_j>2u_{j-1}\ge2\eps>0$, so $1=e_0>e_1>\dots>e_m>0$ and $0<g_j<1$. The numbers $g_j$ and $e_j$ depend only on $d$, $\theta$, $\eps$ and are part of the algorithm. Given $n$, put
\[a_j=\lceil g_j\log n\rceil,\quad p_j=2^{-a_j},\quad\lambda=8m^2(\lceil3\log n\rceil+4),\quad E_j=31\,\kappa_n\lambda^{1/2}(2+\log n)\,p_j^{3/2}n^{1+\eps}.\]
Then $1\le a_j\le\lceil\log n\rceil$ and $n^{-g_j}/2<p_j\le n^{-g_j}$. The integers $a_j$ and $\lambda$ and the comparison in (V3) are evaluated exactly by comparing integer powers, because $g_j$ and $e_j$ are rational; $E_j$ is used only in the analysis. Let $n_0=n_0(d,\theta,\eps)\ge2$ be such that for every $n\ge n_0$ and every $j\in\{1,\dots,m\}$:
\begin{align}
p_jn^{e_{j-1}}/8^{j-1}&\ge16,\label{eq:q2}\\
2E_j+1&\le p_jn^{e_{j-1}}/(4\cdot8^{j-1}),\label{eq:q3}\\
n^{e_m}/8^m&\ge n^{1-\theta\eps}+4.\label{eq:q4}
\end{align}
Such an $n_0$ exists: $p_jn^{e_{j-1}}>n^{e_j}/2$ tends to infinity, which gives \eqref{eq:q2} and takes care of the term $1$ in \eqref{eq:q3}; further, $E_j/(p_jn^{e_{j-1}})\le31\kappa_n\lambda^{1/2}(2+\log n)\,n^{u_{j-1}-g_j/2}$ tends to $0$ because $\kappa_n\lambda^{1/2}(2+\log n)=O(\log^2n)$ and $g_j>2u_{j-1}$ by \eqref{eq:g}; and \eqref{eq:q4} holds for large $n$ because $e_m>1-\theta\eps$. For every $n\ge2$ we have $e^{-\lambda/(8m^2)}\le e^{-4}n^{-3/\ln2}\le e^{-4}n^{-4}$, hence, using $|\cG|\le n^2$,
\begin{equation}\label{eq:small}
(n+1)\,|\cG|\cdot2e^{-\lambda/(8m^2)}\le\tfrac14,\qquad|\cG|e^{-\lambda/2}\le\tfrac1{16},\qquad2|\cG|e^{-2\lambda}\le\tfrac18.
\end{equation}

\subsection{One stage}

Let $1\le j\le m$ and let a state after stage $j-1$ be given, with live set $R$. For a vector $\xi\in\bits^n$ the procedure $\mathrm{STAGE}_j(\xi)$ is the following.

\emph{Step 1 (live candidates).} Let $S=\{i\in R:\xi_i=1\}$. For a gate $G$ of layer $j$ take its collapsed form in the given state and put $A_G=I_G\cap S$ and $q^S_G=\sum_{i\in A_G}c_{G,i}^2$. For $\alpha\in\bits^{R\setminus S}$ let
\[D_G(\alpha)=t_G-\sum_{i\in I_G\setminus S}c_{G,i}\alpha_i-\tfrac12\sum_{i\in A_G}c_{G,i},\]
the margin of $G$ after the variables of $R\setminus S$ are fixed to $\alpha$. Say that $G$ \emph{fails at $\alpha$} if $|A_G|\ge2$ and $D_G(\alpha)^2<4\lambda q^S_G$. For a certified gate $G$ (of a layer below $j$) say that $G$ \emph{drifts at $\alpha$} if $16m^2\bigl(\sum_{i\in I_G\setminus S}c_{G,i}(\alpha_i-\frac12)\bigr)^2>\lambda\hq_G$.

\emph{Step 2 (fixed values).} Choose $\alpha$ by the rule of Lemma~\ref{lem:greedy} for the function
\[F(\alpha)=\sum_{G\text{ of layer }j}|A_G|\cdot[G\text{ fails at }\alpha]+(n+1)\sum_{G\text{ certified}}[G\text{ drifts at }\alpha],\]
with the estimates described below.

\emph{Step 3 (removal).} Let $K$ be the union of the sets $A_G$ over the gates $G$ of layer $j$ that fail at $\alpha$, and let $S'=S\setminus K$.

\emph{Step 4 (values of the removed variables).} For $\beta\in\bits^K$ say that a gate $G$ of layer $j$ with $|A_G|\ge2$ that does not fail at $\alpha$ is \emph{violated at $\beta$} if $\bigl(\sum_{i\in A_G\cap K}c_{G,i}(\beta_i-\frac12)\bigr)^2>\lambda q^S_G$, and that a certified gate $G$ \emph{drifts at $\beta$} if $16m^2\bigl(\sum_{i\in I_G\cap K}c_{G,i}(\beta_i-\frac12)\bigr)^2>\lambda\hq_G$. Choose $\beta$ by the rule of Lemma~\ref{lem:greedy} for the function $F'(\beta)$ that counts the violated gates and the drifting gates.

\emph{Step 5 (new state).} The new restriction has live set $S'$ and fixes $R\setminus S$ to $\alpha$ and $K$ to $\beta$; earlier literal functions are restricted, and earlier certified gates keep $b_G$, $\hq_G$, $j_G$. For each gate $G$ of layer $j$ compute its collapsed form in the new restriction. If $|I_G|\le1$, $G$ becomes literal with $h_G=\tG$. Otherwise $G$ becomes certified with $b_G=[D_G<0]$, $\hq_G=q_G$ and $j_G=j$.

\emph{Estimates.} After multiplication by $2$, each event in $F$ and $F'$, or its complement, says that an integer linear form in the bits not yet assigned lies in an interval of integers whose end points are computed with integer square roots: for example a gate $G$ with $|A_G|\ge2$ (the others never fail) fails at $\alpha$ exactly when $|2D_G(\alpha)|\le\varrho$, where $\varrho$ is the largest integer with $\varrho^2<16\lambda q^S_G$ and $2D_G(\alpha)$ is an integer minus $2\sum_{i\in I_G\setminus S}c_{G,i}\alpha_i$. So for every partial assignment the conditional expectation of $F$ is a weighted sum of at most $|\cG|$ such probabilities, with the weights $|A_G|$, of total at most $n^2$ by the fan-in fact, and $n+1$; that of $F'$ is a sum of at most $|\cG|$ such probabilities. Lemma~\ref{lem:interval} with $t=n^8$ computes each probability within $2n^{-8}$. The estimates of the conditional expectations of $F$ are therefore within $\mu=2n^{-8}\bigl(n^2+(n+1)n^2\bigr)\le6n^{-5}$, and those of $F'$ within $\mu'=2n^{-6}$.

\begin{lemma}[one stage]\label{lem:stage}
Let $n\ge n_0$ and $1\le j\le m$, and let a valid state after stage $j-1$ be given. Let $\Xi_j$ be the family of Lemma~\ref{lem:kwise} for $p=p_j$. Then for at least one $\xi\in\Xi_j$ the state produced by $\mathrm{STAGE}_j(\xi)$ is valid after stage $j$.
\end{lemma}

\begin{proof}
Let $k=|R|$, so $k\ge n^{e_{j-1}}/8^{j-1}$ by (V3), and write $p=p_j$.

\emph{Choice of $\xi$.} For $S$ as in Step~1 and a gate $G$ of layer $j$ with $f_G=|I_G|\ge2$, define $\Phi_G$ as before Lemma~\ref{lem:gate} from the weights $c_{G,i}$, $i\in I_G$, ordered by decreasing absolute value. If $|A_G|\ge2$, then $G$ fails at $\alpha$ exactly when $\bigl|\sum_{i\in I_G\setminus S}c_{G,i}\alpha_i-\zeta\bigr|<2(\lambda q^S_G)^{1/2}$ with $\zeta=t_G-\frac12\sum_{i\in A_G}c_{G,i}$, so by Lemma~\ref{lem:scale} and $\kappa_{|I_G\setminus S|}\le\kappa_{f_G}$ the probability of this over a uniform $\alpha$ is at most $\Psi_G(A_G)$ (if $I_G\subseteq S$, then $V(A_G)=0$ and $\Psi_G(A_G)=1$). Hence
\[X(S):=\E_\alpha\Bigl[\sum_{G\text{ of layer }j}|A_G|\cdot[G\text{ fails at }\alpha]\Bigr]\le\sum_{G:\,f_G\ge2}\Phi_G(A_G).\]
For $\xi$ uniform in $\Xi_j$ the bits $\xi_i$, $i\in I_G$, satisfy the hypothesis of Lemma~\ref{lem:gate}. With $\kappa_{f_G}\le\kappa_n$, $f_G\le n$ and $\sum_Gf_G\le n^{1+\eps}$ (the fan-in fact) this gives $\E_\xi[X(S)]\le E_j$, and $\Pr_\xi[X(S)>2E_j]\le1/2$ by Markov's inequality. Also $|S|=\sum_{i\in R}\xi_i$ has mean $pk$ and, by pairwise independence, variance at most $pk$, so $\Pr_\xi[|S|<pk/2]\le4/(pk)\le1/4$ by Chebyshev's inequality and \eqref{eq:q2}. Fix $\xi\in\Xi_j$ with $|S|\ge pk/2$ and $X(S)\le2E_j$.

\emph{Step 2.} For a certified gate $G$ and uniform $\alpha$, the sum $\sum_{i\in I_G\setminus S}c_{G,i}(\alpha_i-\frac12)$ has independent terms of mean $0$ with ranges of total squared length at most $q_G\le\hq_G$, so by Theorem~\ref{thm:hoeffding} $G$ drifts at $\alpha$ with probability at most $2\exp(-2\lambda\hq_G/(16m^2q_G))\le2e^{-\lambda/(8m^2)}$ (probability $0$ if the sum is empty). By \eqref{eq:small}, $\E_\alpha F\le X(S)+\frac14$. Lemma~\ref{lem:greedy}, with at most $n$ coordinates and $\mu\le6n^{-5}$, gives
\[F(\alpha)\le X(S)+\tfrac14+12n^{-4}\le2E_j+1\le pk/4,\]
by \eqref{eq:q3} and $k\ge n^{e_{j-1}}/8^{j-1}$. Since $pk/4<n+1$, no certified gate drifts at $\alpha$; and $|K|\le F(\alpha)\le pk/4$, so
\begin{equation}\label{eq:live}
|S'|\ge\frac{pk}{2}-\frac{pk}{4}=\frac{pk}4>\frac{n^{-g_j}}{2}\cdot\frac{n^{e_{j-1}}}{4\cdot8^{j-1}}=\frac{n^{e_j}}{8^j}.
\end{equation}

\emph{Step 4.} For uniform $\beta\in\bits^K$, Theorem~\ref{thm:hoeffding} gives in the same way that a gate of layer $j$ that does not fail is violated with probability at most $2e^{-2\lambda}$ (the squared ranges sum to at most $q^S_G$) and that a certified gate drifts at $\beta$ with probability at most $2e^{-\lambda/(8m^2)}$. So $\E_\beta F'\le\frac18+\frac14$ by \eqref{eq:small}, and Lemma~\ref{lem:greedy} gives $F'(\beta)\le\frac38+2n\mu'=\frac38+4n^{-5}<1$. As $F'$ is an integer, no gate is violated and no certified gate drifts at $\beta$.

\emph{Validity of the new state: (V1) and (V3).} (V3) is \eqref{eq:live}. (V1): for earlier literal gates both $h_G$ and $\tG$ are restricted (the further-fixing fact), and for the new literal gates it holds by Step~5.

\emph{(V2) for a gate $G$ certified at a stage $j_G<j$.} $q_G$ does not increase, and by \eqref{eq:drift} the margin decreases by $\sum_{i\in I_G\setminus S}c_{G,i}(\alpha_i-\frac12)+\sum_{i\in I_G\cap K}c_{G,i}(\beta_i-\frac12)$, of absolute value at most $2(\lambda\hq_G)^{1/2}/(4m)$ since $G$ drifts neither at $\alpha$ nor at $\beta$. So $|D_G|\ge(\lambda\hq_G)^{1/2}\bigl(1-\frac{j-1-j_G}{2m}\bigr)-\frac{(\lambda\hq_G)^{1/2}}{2m}$, which is the bound of (V2) at stage $j$; the change is smaller than the old $|D_G|$, so the sign of $D_G$ and with it $b_G=[D_G<0]$ are unchanged.

\emph{(V2) for a gate $G$ of layer $j$ that Step~5 certifies.} In the new state $I_G\subseteq A_G$ has at least two elements, so $|A_G|\ge2$, and $G$ does not fail at $\alpha$, since otherwise $A_G\subseteq K$. By \eqref{eq:drift} its new margin is $D_G(\alpha)-\sum_{i\in A_G\cap K}c_{G,i}(\beta_i-\frac12)$, where $|D_G(\alpha)|\ge2(\lambda q^S_G)^{1/2}$ and the sum is at most $(\lambda q^S_G)^{1/2}$ in absolute value because $G$ is not violated. So $|D_G|\ge(\lambda q^S_G)^{1/2}\ge(\lambda\hq_G)^{1/2}$, as $\hq_G=q_G\le q^S_G$, and $\hq_G>0$.
\end{proof}

\subsection{The algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The algorithm $\mathcal{A}$ deletes the gates with no path to the output gate, computes the parameters of Section~\ref{sec:params} and starts from the state after stage $0$: $R=[n]$ and no status. This state is valid, since $|R|=n=n^{e_0}$. For $j=1,\dots,m$ it runs $\mathrm{STAGE}_j(\xi)$ for the vectors $\xi\in\Xi_j$ in turn and continues with the first resulting state that is valid after stage $j$; validity is tested exactly, by comparing integers (for (V2), $m^2(2D_G)^2\ge\lambda\hq_G(2m-j+j_G)^2$, where $2D_G$ is an integer). If no $\xi$ gives a valid state, $\mathcal{A}$ accepts. After stage $m$ it computes the collapsed form $\tC(y)=[\sum_{i\in R}c_iy_i\ge T]$ of the output gate and accepts if $2T\le\sum_{i\in R}c_i$, and rejects otherwise.

\emph{Correctness.} Let $n\ge n_0$. By Lemma~\ref{lem:stage}, applied $m$ times, $\mathcal{A}$ reaches a valid state after stage $m$. By Lemma~\ref{lem:error} and \eqref{eq:small}, $\Pr_y[C(\rho(y))\ne\tC(y)]\le1/16$. By (V3) and \eqref{eq:q4}, $|R|\ge n^{1-\theta\eps}+4$, so the subcube has at least $16B$ points, $B=2^{n^{1-\theta\eps}}$. If $C$ rejects at most $B$ inputs, then $\Pr_y[C(\rho(y))=0]\le1/16$, so $\Pr_y[\tC(y)=1]\ge7/8$ and $2T\le\sum_ic_i$ by Lemma~\ref{lem:maj}: $\mathcal{A}$ accepts. If $C$ accepts at most $B$ inputs, then $\Pr_y[\tC(y)=1]\le1/8$ and $2T>\sum_ic_i$: $\mathcal{A}$ rejects.

\emph{Running time.} There are $m$ stages with at most $(4n)^5$ vectors $\xi$ each. For one $\xi$, Steps~2 and~4 make at most $n$ choices each, every choice needs at most $2|\cG|$ applications of Lemma~\ref{lem:interval} with $t=n^8$ to integers of $O(L+\log n)$ bits, and the collapsed forms, the integer square roots and the validity test are evaluated exactly in time polynomial in $n$ and $L$. This gives the bound $n^{c_1}L^{c_2}$ for every $n\ge n_0$, with constants $c_1,c_2$ depending only on $d$, $\theta$ and $\eps$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ct}]
Apply Theorem~\ref{thm:main} with $\theta=3^{d-1}$ and $\eps=c^{-d}$: then $\theta\eps=3^{d-1}c^{-d}=\frac13(3/c)^d=\delta$, and $\delta<1$ because $c^d>3^{d-1}$, so $\eps<1/\theta$.
\end{proof}

\section{Open questions}

(1) Is there, at depth two, a deterministic polynomial-time algorithm for some $\theta\le2$ and every $\eps$ with $0<\eps<1/\theta$? By Proposition~\ref{prop:avg}, for $\theta<2$, $\eps\le1/2$ and $\theta\eps<1/2$ an averaging bound for the removal rule of Section~\ref{sec:proof} does not give one. (2) Can the factor $3$ per layer be lowered: is there, for every $d$, an algorithm as in Theorem~\ref{thm:main} for some $\theta\le3^{d-1}-1$? The hypotheses of~\cite[Theorems~4 and~44]{CT19} have $\theta\le1$.

\appendix

\section{The loss of one gate}\label{app:gate}

\begin{proof}[Proof of Lemma~\ref{lem:gate}]
Write $\kappa=\kappa_f$. For $|A|\ge2$ let $i^*=\min A$, the heaviest live index, and for $j\in[f]$ let $X_j=|A\cap\{j+1,\dots,f\}|$. The events $\{i^*=j,\ |A|\ge2\}$, $j=1,\dots,f-1$, partition $\{|A|\ge2\}$, and on such an event $X_j\ge1$ and $|A|=1+X_j\le2X_j$. So $\E[\Phi(A)]$ is the sum over $j$ of the contributions $\E\bigl[\Phi(A)\cdot[i^*=j,|A|\ge2]\bigr]$.

\emph{The index $j=1$.} Since $\Phi(A)\le|A|$, the contribution is at most $\E[\xi_1\cdot2X_1]=2\sum_{l>1}\E[\xi_1\xi_l]\le2p^2f\le2p^{3/2}f$.

\emph{An index $j\ge2$.} Let $N(j)$ be the largest power of $2$ that is smaller than $j$, and $H=\{1,\dots,N(j)\}\subseteq\{1,\dots,j-1\}$. Let $T_j=\sum_{i>j}w_i^2$ and $Q_j=\sum_{i\in A,\,i>j}w_i^2$. Suppose $i^*=j$ and $|A|\ge2$. Then $A\subseteq\{j,\dots,f\}$, $q(A)=w_j^2+Q_j$ and $r(A)^2=4\lambda q(A)\ge w_j^2$. Every $i\in H$ lies outside $A$ and has $\min(w_i^2,r(A)^2)\ge w_j^2$; every $i>j$ outside $A$ has $|w_i|\le|w_j|\le r(A)$. Hence
\[V(A)\ge N(j)\,w_j^2+(T_j-Q_j).\]
If $Q_j\le T_j/2$, then $V(A)>0$ and $q(A)/V(A)\le1/N(j)+2Q_j/T_j$ (the last term read as $0$ if $T_j=0$), so
\[\Psi(A)\le\kappa\,r(A)V(A)^{-1/2}=2\kappa\lambda^{1/2}\bigl(q(A)/V(A)\bigr)^{1/2}\le2\kappa\lambda^{1/2}\bigl(N(j)^{-1/2}+(2Q_j/T_j)^{1/2}\bigr).\]
If $Q_j>T_j/2$, then $\Psi(A)\le1<2Q_j/T_j$. In both cases
\[\Phi(A)\le2X_j\Bigl(2\kappa\lambda^{1/2}N(j)^{-1/2}+2^{3/2}\kappa\lambda^{1/2}(Q_j/T_j)^{1/2}+2Q_j/T_j\Bigr),\]
and the event $\{i^*=j\}$ is contained in $U_j=\{\xi_j=1\text{ and }\xi_i=0\text{ for every }i\in H\}$. The right side is nonnegative, so the contribution of $j$ is at most $\mathrm{(I)}_j+\mathrm{(II)}_j+\mathrm{(III)}_j$, the expectations of the three terms multiplied by $[U_j]$; terms with $T_j=0$ are $0$. Write $\nu=\nu_{N(j)}$ as in Lemma~\ref{lem:empty}. All indices $l,l',i$ below are larger than $j$, so together with $j$ they form a set of at most three indices outside $H$, and Lemma~\ref{lem:empty} applies.
\begin{itemize}[label=$\bullet$]
\item $\E[[U_j]X_j]=\sum_{l>j}\E[\xi_j\xi_l[U_j]]\le fp^2\nu$, so $\mathrm{(I)}_j\le4\kappa\lambda^{1/2}fp^2\nu N(j)^{-1/2}$.
\item By the Cauchy--Schwarz inequality, $\E[[U_j]X_j(Q_j/T_j)^{1/2}]\le\bigl(\E[[U_j]X_j^2]\bigr)^{1/2}\bigl(\E[[U_j]Q_j]/T_j\bigr)^{1/2}$. Here $\E[[U_j]X_j^2]=\sum_{l,l'>j}\E[\xi_j\xi_l\xi_{l'}[U_j]]\le(fp^2+f^2p^3)\nu$ and $\E[[U_j]Q_j]=\sum_{i>j}w_i^2\E[\xi_j\xi_i[U_j]]\le T_jp^2\nu$. So $\mathrm{(II)}_j\le4\sqrt2\,\kappa\lambda^{1/2}p^2\nu(f+pf^2)^{1/2}$.
\item $\mathrm{(III)}_j=\frac4{T_j}\sum_{l>j}\sum_{i>j}w_i^2\,\E[\xi_j\xi_l\xi_i[U_j]]\le\frac4{T_j}\sum_{i>j}w_i^2(p^2\nu+fp^3\nu)=4\nu(p^2+fp^3)$.
\end{itemize}

\emph{Summation over $j\ge2$.} At most $N$ indices $j$ have $N(j)=N$, and $N(j)<f$. Summing over the powers of two $N$ and splitting at $N\le1/p$,
\[\sum_{j\ge2}\nu_{N(j)}N(j)^{-1/2}\le\sum_N\min\bigl(N^{1/2},1/(pN^{1/2})\bigr)\le\frac{2p^{-1/2}}{1-2^{-1/2}}\le7p^{-1/2},\]
since each of the two parts is a geometric sum with ratio $2^{-1/2}$ and largest term at most $p^{-1/2}$. Also $\sum_{j\ge2}\nu_{N(j)}\le\sum_N\min(N,1/p)\le2/p+(\log f)/p$, because the powers of two up to $1/p$ sum to at most $2/p$ and fewer than $\log f$ powers of two lie strictly between $1/p$ and $f$; and $\sum_{j\ge2}\nu_{N(j)}\le f$. So $\sum_{j\ge2}\nu_{N(j)}\le\min\bigl(f,(2+\log f)/p\bigr)$. Therefore:
\begin{itemize}[label=$\bullet$]
\item $\sum_j\mathrm{(I)}_j\le28\,\kappa\lambda^{1/2}p^{3/2}f$.
\item If $pf\le1$, then $(f+pf^2)^{1/2}\le(2f)^{1/2}$, and with $\sum_{j\ge2}\nu_{N(j)}\le f$,
\[\sum_j\mathrm{(II)}_j\le4\sqrt2\,\kappa\lambda^{1/2}p^2(2f)^{1/2}f=8\kappa\lambda^{1/2}p^{3/2}f(pf)^{1/2}\le8\kappa\lambda^{1/2}p^{3/2}f.\]
If $pf>1$, then $(f+pf^2)^{1/2}\le f(2p)^{1/2}$, and with $\sum_{j\ge2}\nu_{N(j)}\le(2+\log f)/p$,
\[\sum_j\mathrm{(II)}_j\le8\kappa\lambda^{1/2}(2+\log f)p^{3/2}f.\]
\item $\sum_j\mathrm{(III)}_j\le4p^2(1+pf)\min\bigl(f,(2+\log f)/p\bigr)\le8(2+\log f)p^2f\le8(2+\log f)p^{3/2}f$; for $pf\le1$ use the bound $f$, for $pf>1$ the bound $(2+\log f)/p$.
\end{itemize}
Adding the contribution of $j=1$ and using $\kappa\lambda^{1/2}\ge1$ and $2+\log f\ge2$, the total is at most
\[\bigl(2+28\kappa\lambda^{1/2}+8\kappa\lambda^{1/2}(2+\log f)+8(2+\log f)\bigr)p^{3/2}f\le31\,\kappa\lambda^{1/2}(2+\log f)\,p^{3/2}f.\qedhere\]
\end{proof}

\section{Averaging over the fixed values stops at ratio two}\label{sec:avg}

Let $s$ be a prime, $n=s^2$, and identify $[n]$ with the points of the affine plane over the field with $s$ elements. Its lines fall into $s+1$ parallel classes of $s$ lines each; the lines of a class partition the points, and two lines of different classes meet in exactly one point. For $1\le M\le s$ fix $M$ of the classes and let $C_{s,M}$ be the depth-two circuit with one bottom gate $[\sum_{i\in\Lambda}x_i\ge\lceil s/2\rceil]$ for every line $\Lambda$ of the fixed classes, whose output gate is the majority of the $Ms$ bottom gates. It has $M(n+s)$ wires, which is at most $n^{1+\eps}$ when $M\le n^{\eps}/2$.

Let $S\subseteq[n]$, let $J\ge0$ be an integer and let $r_\Lambda>0$ for every line $\Lambda$ of the fixed classes. Write $\ell_\Lambda=|\Lambda\cap S|$. For $\alpha\in\bits^{[n]\setminus S}$ the margin of $\Lambda$ is $D_\Lambda(\alpha)=\lceil s/2\rceil-\sum_{i\in\Lambda\setminus S}\alpha_i-\ell_\Lambda/2$; the line $\Lambda$ \emph{fails at $\alpha$} if $\ell_\Lambda>J$ and $|D_\Lambda(\alpha)|<r_\Lambda$, and $S'(\alpha)$ is $S$ minus the union of the sets $\Lambda\cap S$ over the failing lines. Proposition~\ref{prop:avg} states that $\E_\alpha|S'(\alpha)|<n^{1-\theta\eps}/2+1/2$ when $M=\lfloor n^{\eps}/2\rfloor$, $J<\lfloor n^{1/2-\theta\eps}/4\rfloor$ and $r_\Lambda\ge2\ell_\Lambda^{1/2}$ for every $\Lambda$, for every prime $s\ge s_0(\theta,\eps)$. The single-gate ingredient, step (ii) below, is the observation of Kane and Williams~\cite[remark after Lemma~1.1]{KW16} that their restriction lemma is tight for the majority function; the arrangement of the gates along the lines of a plane, which puts every live variable on many gates with disjoint fixed parts, is what the proposition adds. Zhou and Li~\cite[Theorem~1.11]{ZL26} (first posted in November 2026) proved earlier a limit of the same kind for another family: for every $\gamma\in(0,1)$ and every $D\ge D_0(\gamma)$ there is a layer of signed unit-weight gates of fan-in $D$, arranged in square blocks, such that for a live set of density $q\le1/(10D)$ chosen independently of the layer and every product distribution of the fixed values, which may depend on the live set, with means in $[-1+\gamma,1-\gamma]$ in $\pm1$ notation (uniform fixing has mean $0$), the expected sum of the numbers of live inputs of the gates that have at least two live inputs and whose fixed sum, in $\pm1$ notation, is within the number of their live inputs of the threshold is at least $c_0(\gamma)\,W\sqrt D\,q^2$, where $W$ is the number of wires and $c_0(\gamma)>0$. That bound counts live inputs with multiplicity and averages over the live set; Proposition~\ref{prop:avg} bounds the number of distinct live variables that remain, for every live set.

\begin{proof}[Proof of Proposition~\ref{prop:avg}]
Let $\tau=\lfloor n^{1/2-\theta\eps}/4\rfloor$, so $J<\tau$, and let $s$ be so large that $\tau\ge n^{1/2-\theta\eps}/8$, $1\le M\le s$ and $M/2\ge n^{\eps}/5$. For $i\in S$ and a fixed class $j$ let $\Lambda_j(i)$ be the line of class $j$ through $i$.

\emph{(i) Few points see many short lines.} In one class, the lines with $\ell_\Lambda<\tau$ contain fewer than $s\tau$ points of $S$ in all. So fewer than $Ms\tau$ pairs $(i,j)$ have $\ell_{\Lambda_j(i)}<\tau$, and fewer than $2s\tau\le n^{1-\theta\eps}/2$ points $i\in S$ have $\ell_{\Lambda_j(i)}<\tau$ for at least $M/2$ classes $j$. Every other point $i\in S$ has a set $\mathcal{J}(i)$ of more than $M/2$ classes $j$ with $\ell_{\Lambda_j(i)}\ge\tau$.

\emph{(ii) A long line fails with probability at least $\frac15(\tau/s)^{1/2}$.} Let $\ell=\ell_\Lambda\ge\tau$, so $\ell>J$, and let $N'=s-\ell$. The sum $Z=\sum_{i\in\Lambda\setminus S}\alpha_i$ is binomial with parameters $N'$ and $1/2$, and $D_\Lambda(\alpha)=\zeta-Z$ with $\zeta-N'/2=\lceil s/2\rceil-s/2\in\{0,\frac12\}$. If $N'=0$ then $|D_\Lambda|\le\frac12<r_\Lambda$ and $\Lambda$ fails. Let $N'\ge1$ and $\omega=r_\Lambda-1$; then $\omega\ge2\ell^{1/2}-1\ge\ell^{1/2}\ge1$, and $\Lambda$ fails whenever $|Z-N'/2|\le\omega$, because then $|D_\Lambda(\alpha)|\le\omega+\frac12<r_\Lambda$. By Theorem~\ref{thm:hoeffding}, $\Pr[|Z-N'/2|\le N'^{1/2}]\ge1-2e^{-2}>0.72$. If $\omega\ge N'^{1/2}$ this gives failure probability more than $0.72$. Otherwise, the binomial probabilities are symmetric about $N'/2$ and do not increase with the distance from $N'/2$, so the average probability of an integer in $[N'/2-\omega,N'/2+\omega]$ is at least that of an integer in $[N'/2-N'^{1/2},N'/2+N'^{1/2}]$; the first interval contains at least $\omega$ integers and the second at most $2N'^{1/2}+1\le3N'^{1/2}$. Hence $\Pr[|Z-N'/2|\le\omega]\ge0.72\,\omega/(3N'^{1/2})\ge0.24\,(\ell/s)^{1/2}$. In both cases the failure probability is at least $\frac15(\ell/s)^{1/2}\ge\frac15(\tau/s)^{1/2}$, as $\ell\le s$.

\emph{(iii) Independence.} Two lines through $i$ of different classes meet only in $i\in S$, so the sets $\Lambda_j(i)\setminus S$, $j\in\mathcal{J}(i)$, are disjoint and the events that $\Lambda_j(i)$ fails are independent. The point $i$ lies in $S'(\alpha)$ only if none of them occurs. With $\phi=\frac15(\tau/s)^{1/2}\ge n^{-\theta\eps/2}/(5\sqrt8)$ this gives $\Pr[i\in S'(\alpha)]\le(1-\phi)^{M/2}\le\exp(-\phi M/2)\le\exp\bigl(-n^{(1-\theta/2)\eps}/71\bigr)$, using $M/2\ge n^{\eps}/5$ and $25\sqrt8<71$.

\emph{(iv)} Since $\theta<2$, $n\exp\bigl(-n^{(1-\theta/2)\eps}/71\bigr)<\frac12$ for large $s$. With (i), $\E|S'(\alpha)|<n^{1-\theta\eps}/2+\frac12$.
\end{proof}

In the first stage of the algorithm of Section~\ref{sec:proof} on $C_{s,M}$ the weights are $1$, so $q^S_G=\ell_\Lambda$, the failure rule is the one above with $J=1$ and $r_\Lambda=2(\lambda\ell_\Lambda)^{1/2}$, and $K=S\setminus S'(\alpha)$. The proof of Lemma~\ref{lem:stage} bounds $|K|$ by $F(\alpha)\le\E_\alpha F+1$, and $\E_\alpha F\ge|S|-\E_\alpha|S'(\alpha)|$ because $F(\alpha)\ge|K|$ for every $\alpha$; so the number $|S|-\E_\alpha F-1$ of live variables that this bound guarantees is, by the proposition, less than $n^{1-\theta\eps}/2$, whatever $S$ is. The limit is one of averaging: on $C_{s,M}$ itself, let $S$ be the union of $\ell=\lceil n^{1/2-\theta\eps}\rceil+1$ lines of a class that is not among the $M$ fixed ones and fix every other variable to $1$. Then $|S|\ge n^{1-\theta\eps}+s$, every bottom gate has exactly $\ell$ live inputs and margin of absolute value $(s-1-\ell)/2$ (as $s$ is an odd prime for large $s$), and this exceeds $2(\lambda\ell)^{1/2}$ for large $s$ because $\ell=O(n^{1/2-\theta\eps})$ and $\lambda=O(\log n)$; so no gate fails and every bottom gate is certified.

\section*{Status}

Version~1, December 2026. No formal (Lean) proof accompanies this note. The proofs have not been refereed; the checks that were made are described in the AI use statement. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. The problem is Goldreich and Wigderson's, and the setting is Tell's. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Opus 5.5 set the target statements and found and proved the theorems, Claude Fable 5.2 wrote this text from those proofs, and Claude Sonnet 5.5 assisted with repairs and with the literature search. A separate run of Claude Opus 5.5 re-derived the proofs, and an OpenAI model, through the Codex command-line tool, checked the proofs and searched the literature for prior statements of the results; the repairs found are applied. These checks are not peer review.

\end{document}